\documentclass[a4paper,11pt,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,mathrsfs}
\usepackage[expansion=false]{microtype}
\usepackage[inner=23mm,outer=23mm,top=24mm,bottom=23mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{needspace,xcolor}
\definecolor{linkblue}{RGB}{20,66,103}
\usepackage[unicode,bookmarksnumbered,colorlinks,linkcolor=linkblue,
  urlcolor=linkblue,citecolor=linkblue,
  pdftitle={A twisted second moment without conjugation for the natural family of cubic Hecke L-functions},
  pdfsubject={Cubic Hecke characters, cubic Gauss sums and triple Dirichlet series}]{hyperref}
\usepackage{bookmark}
\hypersetup{bookmarksdepth=2,pdfauthor={Ziwei Hong and Mo Li}}
\allowdisplaybreaks[1]

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\av}[1]{\frac{1}{2\pi i}\int_{(#1)}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\Res}{\operatorname*{Res}}
\newcommand{\eps}{\varepsilon}
\newcommand{\half}{\tfrac12}
\newcommand{\wh}{\widehat}
\newcommand{\ph}{\widehat\Phi}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\OO}{\mathcal O}
\newcommand{\ff}{\mathfrak f}
\newcommand{\pp}{\mathfrak p}
\newcommand{\la}{\mathfrak l}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cube}{\mathcal C_3}
\newcommand{\cD}{\mathcal D}
\newcommand{\Nm}{\mathrm N}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\GG}{\mathscr G}
\newcommand{\ZZ}{Z_H}
\newcommand{\IZ}{I(S)}
\newcommand{\nn}{\boldsymbol\nu}
\newcommand{\ts}{\boldsymbol s}
\newcommand{\Bsum}{\mathscr B_H}
\newcommand{\sfS}{\sideset{}{^\flat}\sum}
\newcommand{\zS}{\zeta_K^S}
\newcommand{\ResH}{\mathcal C_H}
\newcommand{\bbC}{\mathbb C}
\newcommand{\et}{e_{\mathrm{tr}}}

\title[The natural family of cubic Hecke characters]
  {A twisted second moment without conjugation for the natural family of cubic Hecke $L$-functions}
\author{Ziwei Hong}
\address[Ziwei Hong]{School of Mathematics, Renmin University of China\newline
  \hspace*{\parindent}School of Mathematics and Statistics, University of New South Wales}
\email{\href{mailto:hongziwei@live.com}{hongziwei@live.com}}
\author{Mo Li}
\address[Mo Li]{The Chinese University of Hong Kong, Shenzhen}
\email{\href{mailto:limof1995@gmail.com}{limof1995@gmail.com}}
\date{}

\begin{document}
\begin{abstract}
We study the twisted second moment without conjugation of cubic
Hecke $L$-functions over $\Q(\sqrt{-3})$, taking one character
for each nonunit squarefree conductor away from $3$. For a fixed ideal twist we obtain a main term of
order $X$ with a power saving for smooth weights and for the sharp
cutoff. We continue the associated triple Dirichlet series to a
neighborhood of the central point after removing a simple pole.
The proof uses a relation between two mean squares of cubic Gauss
sums and preserves the original coefficients of the family.
\end{abstract}

\maketitle
\setlength{\abovedisplayskip}{5pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{5pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{2pt plus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}
\setlength{\jot}{2.5pt}

\begingroup
\small
\renewcommand{\baselinestretch}{0.97}\selectfont
\tableofcontents
\endgroup

\section{Introduction}

Let $K=\Q(\sqrt{-3})$, $\OO=\Z[\omega]$, $\omega=e^{2\pi i/3}$,
$\lambda=\sqrt{-3}$ and $\la=(\lambda)$. Let $S$ consist of $\la$
and the infinite place, and let $\IZ$ denote the nonzero integral
ideals coprime to $3$. Write the conductor of a primitive cubic
Hecke character $\chi$ as $\ff_\chi=\la^{e_\chi}\ff_\chi^S$,
where $\ff_\chi^S\in\IZ$.

Let $\mathcal F$ consist of the primitive Hecke characters of
exact order three with $e_\chi\le2$ for which, at every
$\pp\mid\ff_\chi^S$, the $\pp$-component of $x\mapsto\chi((x))$
is the cubic residue character $x\mapsto(x/\pp)_3$.
For fixed $H\in\IZ$ we study
\begin{equation}\label{defM}
 S_H(X;\Phi)=
 \sum_{\chi\in\mathcal F}\chi(H)L^S(\half,\chi)^2
       \Phi\!\left(\frac{\Nm\ff_\chi^S}{X}\right),
\end{equation}
where $L^S$ omits the Euler factor at $\la$ and $\chi(H)=0$
if $(H,\ff_\chi)\ne1$.

The map $\chi\mapsto\ff_\chi^S$ is a bijection from $\mathcal F$
onto the nonunit squarefree ideals in $\IZ$. Indeed, at $\pp\nmid3$
the principal units admit no nontrivial cubic character, so each
ramified $\pp$ occurs in the conductor exactly once. Our choice
of the residue character fixes one of the two possibilities at
each such $\pp$. The component at $\la$ is then determined by
the units, as we show in Section~\ref{sec:local}.

Identify each ideal in $\IZ$ with its unique primary generator
$a\equiv1\pmod3$. By cubic reciprocity the character corresponding
to $a$ satisfies
\[
 \xi_a((b))=\left(\frac b a\right)_3=\left(\frac a b\right)_3
 \qquad (b\equiv1\pmod3,\ (a,b)=1).
\]
Thus \eqref{defM} becomes
\begin{equation}\label{parammoment}
 S_H(X;\Phi)=
 \sum_{\substack{a\in\IZ\\a\ne1}}\mu_K^2(a)\,\xi_a(H)
            L^S(\half,\xi_a)^2\Phi\!\left(\frac{\Nm a}{X}\right).
\end{equation}
Here $\mu_K$ is the ideal M\"obius function. Its square selects
the prime-to-$3$ conductors in \eqref{defM}. This is the family
and ordering of \cite[(1.5)]{Hong} with the unit ideal omitted.
There is no restriction modulo $9$.

We take $\Phi\in C_c^\infty(0,\infty)$ or $\Phi=\ind_{(0,1]}$ and
write $\ph(w)=\int_0^\infty\Phi(y)y^{w-1}\dd y$ for $\Rea w>0$.
In the latter case we write $S_H(X)$. We take the square without
conjugation. For the full central value the functional equation gives
\[
 L(\half,\xi_a)^2=\epsilon_a |L(\half,\xi_a)|^2 ,
\]
where the root number $\epsilon_a$ varies with $a$.
The local factor removed in \eqref{parammoment} also depends on $a$.

\subsection{The main result}
Let $\cube$ denote the set of cubes in $\IZ$ and
$\rho_S=\Res_{w=1}\zS(w)$. Write $\tau(r)=\sum_{mn=r}1$ for the
ideal divisor function and put
\begin{equation}\label{constant}
 C_H=\frac{\rho_S}{\zS(2)}
 \sum_{\substack{r\in\IZ\\Hr\in\cube}}
 \frac{\tau(r)}{\sqrt{\Nm r}}
 \prod_{\pp\mid Hr}\left(1+\frac1{\Nm\pp}\right)^{-1}.
\end{equation}
The series converges absolutely and $C_H>0$.

\begin{thm}\label{central}
There exists $\delta>0$ such that, for either choice of $\Phi$,
\begin{equation}\label{main}
 S_H(X;\Phi)=C_H\ph(1)X+O_{H,\Phi}(X^{1-\delta}).
\end{equation}
In particular $S_H(X)=C_H X+O_H(X^{1-\delta})$.
\end{thm}

For $H=(1)$, writing $q=\Nm\pp$ in each factor, we obtain
\begin{equation}\label{C1}
 C_1=\frac{\rho_S}{\zS(2)}
 \prod_{\pp\nmid3}\left[1+\frac q{q+1}
 \left(\frac{1+2q^{-3/2}}{(1-q^{-3/2})^2}-1\right)\right].
\end{equation}
In fact $Hr$ is a cube precisely when $r=r_H b^3$, where
$v_\pp(r_H)$ is the least nonnegative residue of $-v_\pp(H)$
modulo three. Since $\tau(r_Hb^3)\le\tau(r_H)\tau(b^3)$,
\begin{equation}\label{sumcub}
 \sum_{Hr\in\cube}\tau(r)(\Nm r)^{-1/2+\gamma}<\infty
                         \qquad(0\le\gamma<1/6).
\end{equation}
This proves the assertion after \eqref{constant}, and summing
$\sum_{k\ge0}(3k+1)q^{-3k/2}$ gives \eqref{C1}.

\subsection{The triple Dirichlet series}
A superscript $\flat$ on a sum over $a$ restricts it to squarefree
$a\in\IZ$ with $a\ne1$. For $\Rea s_1,\Rea s_2,\Rea w>1$ define
\begin{equation}\label{triple}
 \ZZ(s_1,s_2,w)=\sfS_a
  \frac{\xi_a(H)L^S(s_1,\xi_a)L^S(s_2,\xi_a)}{(\Nm a)^w}.
\end{equation}
For $\min_j\Rea s_j>1/3$ let
\begin{equation}\label{res}
 \ResH(\ts)=\frac{\rho_S}{\zS(2)}
 \sum_{\substack{m,n\in\IZ\\Hmn\in\cube}}
 \frac{1}{(\Nm m)^{s_1}(\Nm n)^{s_2}}
 \prod_{\pp\mid Hmn}(1+(\Nm\pp)^{-1})^{-1},
 \qquad \ts=(s_1,s_2).
\end{equation}

\begin{thm}\label{tube}
There are $\eta,\delta>0$ such that
\[
 \ZZ(s_1,s_2,w)-\frac{\ResH(\ts)}{w-1}
\]
extends holomorphically to
$\min_j\Rea s_j>\half-\eta$, $\Rea w>1-\delta$,
with polynomial growth in the imaginary parts on compact subsets
of the real base. For smooth $\Phi$ we have, locally uniformly in
these $s_1,s_2$,
\begin{equation}\label{shifted}
 \sfS_a \xi_a(H)L^S(s_1,\xi_a)L^S(s_2,\xi_a)
       \Phi(\Nm a/X)=\ResH(\ts)\ph(1)X+O_{H,\Phi,\ts}(X^{1-\delta/2}).
\end{equation}
\end{thm}

\subsection{Related work and method}
David, Florea and Lal\'in \cite{DFLnv} used a mollified absolute
second moment to prove nonvanishing for cubic characters over
function fields. Goel and Ray \cite{GR} study the square without
conjugation in the non-Kummer case. Over $K$, David, de Faveri,
Dunn and Stucky \cite{DFDS} evaluated the smoothed absolute
second moment for squarefree $a\equiv1\pmod9$ and proved
positive-proportion nonvanishing. For the family in \eqref{parammoment},
de Faveri \cite[Theorem~1.3]{dF} obtained a secondary polynomial
in the absolute second moment. Hong \cite[Theorem~1.2]{Hong}
determined its leading coefficient. We use the latter theorem
only for the sharp cutoff.

With primary generators in the construction of Diaconu, Ion,
Pa\c{s}ol and Popa \cite[Sections~2--3]{DIPP}, the case $r=3$,
$\kappa=1$ of their Theorem~10.5.2 concerns the same squarefree
family, up to the unit ideal.
The distinction is in the product of $L$-functions. In
\cite[(17)]{DIPP} the two varying characters are $\xi_a$ and
$\bar\xi_a$, whereas both factors in \eqref{triple} have character
$\xi_a$. For a cubefree twist $H$, the respective
diagonal conditions away from the excluded primes are
\[
      Hmn^{-1}\in I_K^3
      \qquad\text{and}\qquad Hmn\in\cube ,
\]
where $I_K$ is the group of fractional ideals.
In the first case $m=n$ already gives a logarithm when $H=1$.
In the second case the residue converges absolutely by \eqref{sumcub}.
Applying the functional equation to one factor introduces the varying
root number, which the fixed ideal twist does not supply.

For squarefree $a$ the correction polynomial in \cite[(17)]{DIPP}
is already one. Their proof constructs a larger series with
correction polynomials and sieves it. We work throughout with
\eqref{triple}. Summing first over $a$ gives the single quotient
\eqref{ratio} and a simple pole at $w=1$ for $Hmn\in\cube$.

For the remaining terms put $P\asymp\Nm(mn)$. When $P$ is close
to $X$ we apply the functional equation in $a$. After separating
repeated prime factors, the Gauss sum of $uv$ contains the factor
$\overline{(v/u)_3}$. We use this factor in the cubic large sieve
when both $u$ and $v$ are long. When one is short, we fix it and
estimate a single Gauss sum polynomial. For larger $P$ we instead
apply the two functional equations in \eqref{triple}. The dual
length is then of order $X^2/P$ and the square of the root number
brings in a second Gauss sum polynomial.

The main estimate is Corollary~\ref{boosted}. For polynomials
of length $A$ and twists of length $D$ with $b=e=1$,
it gives a mean square of order at most
$(AD)^\eps(D+A^{2/3}D^{1/3})$ in the normalization of
\eqref{polynomial}. This saves a power over $A$ as soon as $D$ is
shorter than $A$ by a power. The point is that Poisson summation
takes the first mean square into the second and conversely.
We can therefore use the functional equation of a single cubic
Gauss series to bound both. Proposition~\ref{annular} then gives
a summable estimate in $P$ near the center. Bochner's tube theorem
extends the result to the independent shifts in Theorem~\ref{tube}.

\subsection{Notation}
We write $|x|_K=\Nm x$ for the absolute norm, $\rad(x)$ for
the product of the distinct prime ideals dividing $x$, and $x\sim U$ for
$U\le |x|_K<2U$. Except in sums over the full lattice, elements
prime to $3$ are taken primary. A smooth weight has fixed compact
support in the positive orthant unless specified otherwise.
Write $\|W\|_k$ for the maximum of the supremum norms of its logarithmic
derivatives of order at most $k$, including $W$. Implied constants
may depend on $H$ and the fixed supports. Smooth separations below
use Fourier inversion in the logarithms. Repeated integration by
parts absorbs any fixed polynomial loss in the frequencies at
the cost of finitely many seminorms.

\section{The pole and the functional equations}\label{sec:local}

\subsection{The family and its conductors}
To justify the parametrization in \eqref{parammoment}, let
$\pp$ lie above a rational prime $p\ne3$. The principal units
at $\pp$ form a pro-$p$ group. Hence a ramified cubic character
has conductor exponent one there, and its restriction to the units
factors through $(\OO/\pp)^\times$. This cyclic group has two
characters of order three, $(\,\cdot\,/\pp)_3$ and its conjugate.

For primary $c$ write $\chi_c(x)=(x/c)_3$, with the value zero
when $(c,x)\ne1$. For $c\equiv1+c_2\lambda^2+c_3\lambda^3\bmod9$
with $c_2,c_3\in\{-1,0,1\}$, the supplementary laws \cite[(1.5)]{DR} give
\begin{equation}\label{supplement}
       \chi_c(\omega)=\omega^{c_2},\qquad
       \chi_c(\lambda)=\omega^{-c_3}.
\end{equation}
These two characters generate the dual of the primary classes modulo
$9$. For $I\in\IZ$ write $I=AB^2 t^3$ with $AB$ squarefree and
allow $(t,AB)\ne1$. By cubic reciprocity the primitive character
$\xi_I$ corresponding to $(I/\,\cdot\,)_3$ on primary arguments
has tame part $\chi_A\bar\chi_B$. There is a unique character
$\theta$ modulo $3$ with $\theta(-1)=1$ and
$\theta(\omega)=\overline{\chi_A(\omega)}\chi_B(\omega)$, since
$\OO^\times\to(\OO/3)^\times$ is an isomorphism. The product
\[
       \xi_I((x))=\chi_A(x)\bar\chi_B(x)\theta(x)
\]
is trivial on units and hence determines $\xi_I$ uniquely, as $K$
has class number one. We evaluate $\theta$ at its
conductor $\la^e$, taking it identically one for $e=0$.
Thus $e=0$ or $2$, and $\ff_{\xi_I}=\la^e(AB)$. In particular
$\xi_I$ is principal exactly when $I\in\cube$. The symbol itself
may have extra zeros at primes of $t$.

Taking $I=a$ squarefree gives $A=a$, $B=t=1$ and $\ff_{\xi_a}^S=a$.
Conversely the prescribed components of $\chi\in\mathcal F$ give
$\chi=\xi_a$ for $a=\ff_\chi^S$, proving \eqref{parammoment}.
Allowing a prime to occur in $B$ would conjugate its local
character without changing its conductor exponent.

\subsection{The parameter series}
Write $S(I)$ for $S$ enlarged by the primes of $I$. In the domain
of absolute convergence we have
\begin{align}
 \ZZ(s_1,s_2,w)&=\sum_{m,n\in\IZ}
       \frac{\cD_{Hmn}(w)}{(\Nm m)^{s_1}(\Nm n)^{s_2}},\label{open}\\
 1+\cD_I(w)&=1+\sfS_a\frac{\xi_a(I)}{(\Nm a)^w}
 =\prod_{\pp\nmid3I}(1+\xi_I(\pp)(\Nm\pp)^{-w})
 =\frac{L^{S(I)}(w,\xi_I)}{L^{S(I)}(2w,\xi_I^2)}.\label{ratio}
\end{align}
The initial $1$ restores $a=1$. For $\Rea w>1/2$ the denominator
is nonzero. For a cube $I$ the quotient is
\begin{equation}\label{cubeD}
 \frac{\zS(w)}{\zS(2w)}
       \prod_{\pp\mid I}(1+(\Nm\pp)^{-w})^{-1}.
\end{equation}
This gives \eqref{res} by \eqref{sumcub}. More precisely, if
$\sigma=\min_j\Rea s_j>1/3$ and $\Rea w>1/2$, then the cube part
of \eqref{open} minus $\ResH(\ts)/(w-1)$ is holomorphic. Indeed the
finite product in \eqref{cubeD} is $O_\eps((\Nm I)^\eps)$ locally
uniformly, and the pole can be removed on a small circle about $1$.
For $\sigma>5/4$ the noncube part converges normally in the same
$w$-range by convexity, since $\Nm\ff_{\xi_I}\ll\Nm I$ and the
omitted factors cost $O_\eps((\Nm I)^\eps)$. All these estimates
have polynomial growth in the imaginary parts on compact real bases.

\subsection{Gauss sums}
Let $\et(z)=\exp(2\pi i(z+\bar z))$. Put
\[
 \GG(c)=\frac{1}{\sqrt{\Nm c}}\sum_{x\bmod c}\chi_c(x)\et(x/c).
\]
By \cite[(1.7)--(1.8)]{DR} and reciprocity,
\begin{equation}\label{twistmult}
  |\GG(c)|=\mu_K^2(c),\qquad
  \GG(uv)=\GG(u)\GG(v)\overline{\chi_u(v)} .
\end{equation}
We abbreviate $\mu_K$ to $\mu$ below.
For $\xi=\xi_I$ nonprincipal put $F=\Nm\ff_\xi$ and
$c_K=3/(2\pi)^2$. The completed function
$(c_K F)^{s/2}\Gamma(s)L(s,\xi)$ satisfies the functional
equation with dual character $\bar\xi$ and root number
\begin{equation}\label{rootfac}
 \epsilon_\xi
 =\kappa_\theta\theta(AB)\chi_A(\lambda^{e+1})
              \overline{\chi_B(\lambda^{e+1})}\GG(A)\overline{\GG(B)} .
\end{equation}
Indeed, the different is $(\lambda)$, so the additive factor in the
primitive Gauss sum is $\et(x/(\lambda^{e+1}AB))$. Substitute
$x=\lambda^{e+1}B x_1+\lambda^{e+1}A x_2+ABx_3$.
The cross factors $\chi_A(B)\bar\chi_B(A)$ cancel, and
$\kappa_\theta=3^{-e/2}\sum_{x\bmod\lambda^e}\theta(x)
\et(x/\lambda^{e+1})$ for $e>0$, with $\kappa_\theta=1$ otherwise.
In particular $\epsilon_{\xi_a}$ for squarefree $a\ne1$ is
$\GG(a)$ times a phase depending only on $a\bmod9$.

Mellin inversion and the functional equation give, over all
nonzero integral ideals,
\begin{equation}\label{rawFE}
 \begin{aligned}
 \sum_b \xi(b)\Phi(\Nm b/L)&=
 \epsilon_\xi\frac{L}{\sqrt{c_K F}}\sum_g\bar\xi(g)
           \widetilde\Phi\left(\frac{L\Nm g}{c_K F}\right),\\
 \widetilde\Phi(y)&=\av2 \ph(1-s)\frac{\Gamma(s)}{\Gamma(1-s)}
 y^{-s}\dd s .
 \end{aligned}
\end{equation}
Here $\Phi$ is smooth. Moving the last line to $-1/2$ across
zero or arbitrarily far to the right proves boundedness at zero
and rapid decay at infinity, also for logarithmic derivatives.

\section{Mean squares of two cubic Gauss polynomials}\label{sec:iteration}

A single Gauss sum occurs when we apply the functional equation in
the parameter $a$. Its square occurs when we apply both functional
equations in the product of $L$-functions. Poisson summation
interchanges the two mean squares, so the functional equation of
the cubic Gauss series is needed only for the first.

Let $W$ be smooth with support in $[1/2,2]$ and $|\theta|\le1$
on the primary classes modulo $9$. For $i=1,2$ put
\begin{align}
 P_i(d,e;A,b)&=\frac1{\sqrt A}\sum_{(u,b)=1}
  \theta(u)\GG(u)^i \chi_u(d)^i\overline{\chi_u(e)^i}\,
                                     W(|u|_K/A),\label{polynomial}\\
 J_i(A,D,E;b)&=\sum_{\substack{|d|_K\le D\\|e|_K\le E}}
                  |P_i(d,e;A,b)|^2.\label{square}
\end{align}
Here $b$ is an integral ideal prime to $3$ and $A,D,E\ge1$
up to fixed factors. Neither $d$ nor $e$ is required to be squarefree.

\begin{thm}\label{mean-square}
For every $\eps>0$ there is $k=k(\eps)$ such that
\begin{equation}\label{initial-bound}
 J_i(A,D,E;b)\ll_\eps
   (ADE |b|_K)^\eps\|W\|_k^2 |b|_K E(D+A),\qquad i=1,2 .
\end{equation}
\end{thm}

The dependence on $A$ in \eqref{initial-bound} is linear up to $A^\eps$.
Indeed, $\chi_u(d)$ in $P_1(d,1;A,b)$ gives the Gauss series
with argument $d^2$ up to cubes and a factor at $3$. Its residue
vanishes if a prime away from $3$ occurs twice in the cubefree
part of the argument. This allows us to enlarge the $d$-range
in $J_2$ while controlling the pole after Poisson summation.

For comparison, Heath-Brown \cite[Sections~7--8]{HB} iterates
Poisson summation in the cubic large sieve. For two outer
variables, see de Faveri \cite[Proposition~8.1]{dF}. In the present
argument it is essential to retain the coefficients $\GG(u)^i$
and the direction of each twist. For example, the sum with
$\GG(u)\bar\chi_u(d)$ exhibits the polar term in
\cite[(2.3)--(2.4)]{dFDH}. In \eqref{polynomial} with $i=e=1$
we have $\GG(u)\chi_u(d)$ instead. The weight in \eqref{inflated}
will allow the exact divisor sum \eqref{qsplits} after Poisson
summation, keeping the transformed polynomial in the same pair.

\subsection{A relation between the two mean squares}

We let $\ll_*$ absorb an arbitrarily small power of $2ADE|b|_K$
and a fixed smooth seminorm of the weight to the appropriate power.
Finite Fourier inversion and Cauchy--Schwarz reduce $\theta$ to a
character. By dyadic subdivision we may replace $[1/2,2]$ by any
fixed compact subinterval of $(0,\infty)$.

\begin{lem}\label{pairtrans}
Let $D\le P\le D+A^2$. Then $J_i(A,D,E;b)$ is bounded by
$O_*(E(P+A))$ plus a sum over $O(\log^3(2A))$ dyadic
ranges, each contributing
\begin{equation}\label{pairrec}
 \ll_* \frac{P}{A}
 \sup_{|b'|_K\ll |b|_K F L}
       J_{3-i}\left(\frac A{FL},\frac{C A^2 E}{P F L},1;b'\right)
\end{equation}
with $FL\ll A$. Here we take a uniform upper bound for the
mean square on the right over the class characters and the
transformed weights of bounded seminorms. We also allow
the second argument to be multiplied by $2^j$ for $j\ge0$,
with a corresponding factor $O_B(2^{-Bj})$ for any fixed $B$.
We interpret a sum over an empty range as zero.
\end{lem}
\begin{proof}
Choose $\Psi\in C_c^\infty([0,\infty))$ nonnegative with
$\Psi\ge1$ on $[0,1]$. For fixed $e$ the contribution to
\eqref{square} is at most
\begin{align}
 \frac1A\sum_{\substack{l\ {\rm sf}\\(l,be)=1}}
 |l|_K\sum_{d\in\OO}\Psi\left(\frac{|l|_K^2\Nm d}{P}\right)
 \left|\sum_{(n,b)=1}\theta(n)\GG(n)^i
   \chi_n(ld)^i\overline{\chi_n(e)^i}
   W\left(\frac{|ln|_K}{A}\right)\right|^2.
 \label{inflated}
\end{align}
Here $l,n$ are primary, $d$ runs over $\OO$ and $\chi_1(0)=1$.
The term $l=1$ gives the inequality. The remaining terms allow
the M\"obius summation in \eqref{qsplits}.

The diagonal contributes
\[
 \ll\frac1A\sum_{|l|_K\ll A}
 |l|_K(1+P/|l|_K^2)\frac{A}{|l|_K}\ll A+P.
\]
For $n_1\ne n_2$ write $n_a=fu_a$, $a=1,2$, with $(u_1,u_2)=1$.
Then $lfu_1u_2$ is squarefree and prime to $be$. To remove
$(d,f)=1$ write $d=rx$ and sum over $r\mid f$ with weight
$\mu(r)$, an identity valid also at $d=0$. The character
$\chi_{u_1}^i\bar\chi_{u_2}^i$ of $x$ is primitive modulo $u_1u_2$,
so the zero frequency vanishes.

We apply Poisson summation for the pairing $\mathcal E(xy)$,
where $\mathcal E(z)=\et(z/\lambda)$, and put
\[
  \Psi^\natural(v)=\frac2{\sqrt3}\int_{\bbC}
          \Psi(|x|^2)\mathcal E(-x\sqrt v)
                         \dd(\Rea x)\dd(\Ima x).
\]
This measure makes $\OO$ self-dual of covolume one, and $v$
is the squared absolute value of the dual variable. For $h\ne0$
the weight, including $|l|_K/A$, is
\begin{equation}\label{pairscl}
 \frac{P}{A |l r|_K\sqrt{|u_1u_2|_K}}\,
 \Psi^\natural\left(\frac{P\Nm h}
    {|l|_K^2 |r u_1u_2|_K}\right).
\end{equation}
By the Chinese remainder theorem the normalized Fourier transform
at $u_1$ gives $\bar\chi_{u_1}(h/\lambda)^i$ times $\GG(u_1)$
for $i=1$ and $\overline{\GG(u_1)}$ for $i=2$, with $\lambda$
inverted modulo $u_1$. The factor at $u_2$ is conjugate in form.
Cubic reciprocity cancels $\chi_{u_1}(u_2)^i\bar\chi_{u_2}(u_1)^i$,
and the character involving $\lambda$ is absorbed into $\theta$.

Multiplying by $\GG(u_1)^i$ gives $\GG(u_1)^{i'}$ with $i'=3-i$.
The remaining original twist at $u_1$ is
$\bar\chi_{u_1}(f)^i\chi_{u_1}(lr)^i\bar\chi_{u_1}(e)^i$.
Thus the full factor, up to a class character, is
\begin{equation}\label{pairphase}
 \GG(u_1)^{i'}\chi_{u_1}\big((f/r)e h\big)^{i'}
                           \overline{\chi_{u_1}(l)^{i'}}.
\end{equation}
All coprimality conditions remain in force even when opposite
powers of a symbol cancel.

We have applied Poisson summation only to coprime pairs. We now
extend the product of \eqref{pairphase} and its conjugate to all
pairs and impose $(u_1,u_2)=1$ by M\"obius inversion. We must
subtract the nonzero frequencies at $u_1=u_2=1$. Here the sum
of $|\Psi^\natural|$ in \eqref{pairscl} over $h\ne0$ is
$O(|l|_K^2|r|_K/P)$, giving $O(|l|_K/A)$ for each $l,f,r$
with $|lf|_K\asymp A$ and $O_*(A)$ in total for each $e$.

Write $u_a=km_a$ in the M\"obius sum and put $q=lk$, squarefree
and prime to $fbe$. We retain $(m_i,qfbe)=1$. The $k$-factors in the two copies of
\eqref{pairphase} give $\ind_{(k,h)=1}$. In \eqref{pairscl} we
can replace $(l,u_1,u_2)$ by $(q,m_1,m_2)$, and the weights now
depend on $qfm_1,qfm_2$. By \eqref{twistmult} the factor at $m_1$ is
\[
   \GG(m_1)^{i'}\chi_{m_1}\big((f/r)e h\big)^{i'}
                        \overline{\chi_{m_1}(q)^{i'}} .
\]
All other factors depend on $l,k$ only through $q$, so summing
over $q=lk$ gives
\begin{equation}\label{qsplits}
             \sum_{k\mid q}\mu(k)\ind_{(k,h)=1}=\ind_{q\mid h}.
\end{equation}
This uses both $|l|_K$ and the scale $P/|l|_K^2$ in \eqref{inflated}.
With $h=qh'$ the symbol has argument $(f/r)eh'$ and we retain
$(m_1,q)=1$. It enforces $(m_1,f/r)=1$ but we must still exclude
primes dividing $r$. Thus $(m_a,b')=1$ with $b'=brq$ for $a=1,2$.

Fix $|f|_K\asymp F$, $|q|_K\asymp L$, $|r|_K\asymp R$.
Then $|m_i|_K\asymp U=A/(FL)$ and \eqref{pairscl} gives the
effective ranges
\[
       \Nm h'\ll \frac{A^2 R}{P F^2 L},\qquad
       \Nm\big((f/r)e h'\big)\ll\frac{A^2 E}{P F L}.
\]
The unit and $\lambda$-power in $h'$ give only finitely many class
characters modulo $9$, with logarithmically many possible powers.
For fixed $q,r$ let $z$ be the primary part of $(f/r)eh'$.
There are at most $\tau(z)^2$ choices for $f/r$, $e$ and the
primary part of $h'$.

To use this multiplicity bound, insert smooth cutoffs on a slightly
larger rectangle and separate the weights by Fourier inversion in
$\log(|m_i|_K/U)$, $i=1,2$. In the initial range of $\Nm h'$
or its $j$-th dyadic enlargement, the rapid decay of $\Psi^\natural$
and its derivatives bounds the Fourier density by
$\ll_{B,K}2^{-Bj}(1+|t_1|+|t_2|)^{-K}$. Taking absolute values
and applying Cauchy--Schwarz gives mean squares whose weights
depend on $z$ only through the class characters. The seminorms
of the modulated cutoffs grow polynomially, so we choose $K$
after fixing their order. This also covers complex $W$.

The prefactor in \eqref{pairscl} is $\ll P/(ALRU)$. Normalizing
the two polynomials costs $U$ and summing over $q,r$ costs $O(LR)$,
which proves \eqref{pairrec} with the stated decay in $j$.
\end{proof}

For $0\le\alpha\le1$ let $\mathcal P_i(\alpha)$ denote the
estimate
\begin{equation}\label{pairprop}
       J_i(A,D,E;b)\ll_* |b|_K E (D+A) A^\alpha.
\end{equation}
By Lemma~\ref{pairtrans} with $P=D$, $\mathcal P_{3-i}(\alpha)$
at $E=1$ implies $\mathcal P_i(\alpha)$ for all $E$, since
apart from $|b|_K$ the transformed terms satisfy
\[
 \frac D A FL
 \left(\frac{A^2 E}{D F L}+\frac A{FL}\right)
 \left(\frac A{FL}\right)^\alpha
             \ll (AE+D)A^\alpha.
\]

\subsection{The functional equation of the cubic Gauss series}

\begin{lem}\label{pairshort}
Assume $\mathcal P_1(\alpha)$ for $0\le\alpha\le1$.
Then for all $A,D$ we have
\begin{equation}\label{onedshort}
 J_1(A,D,1;b)\ll_*
       |b|_K D^{1+\alpha}+ A^{2/3} D^{1/3}.
\end{equation}
\end{lem}
\begin{proof}
For $g(x,c)=\sum_{y\bmod c}\chi_c(y)\et(xy/c)$ put
\[
 \psi_b(x,s)=\sum_{(c,b)=1} g(x,c)|c|_K^{-s},\qquad
 Z(x,s)=\zS(3s-2)\psi_1(x,s).
\]
We use Patterson's
results \cite{Pat} in the normalization of David, de Faveri, Dunn
and Stucky \cite[Lemma 6.1, Corollary 6.2, Lemma 6.3 and (6.11)--(6.16)]{DFDS}.
In $\Rea s>1$ the only possible pole of $\psi_1$ is simple
at $4/3$. At $x=\xi c^2 v$, with $cv$ squarefree and
$\xi$ a unit times a bounded power of $\lambda$, the residue
vanishes unless $c=1$, and is then $O(|v|_K^{-1/6})$.
Moreover, $p(s)Z(x,s)$, where $p(s)=(s-4/3)(s-2/3)$, is
holomorphic and of polynomial growth in the strip
$1/4\le\Rea s\le7/4$. For $\Rea s<1$, the functional equation
expresses $Z(x,s)$ as a finite linear combination of
$(\Nm x)^{1-s}Z(\xi' x,2-s)$, with coefficients given by a
gamma quotient and local factors at $3$.
For bounded $v_\la(x)$ these are holomorphic of polynomial growth
on closed substrips of $1/4\le\Rea s<1$. The quotient is
$G_\infty(2-s)/G_\infty(s)$, where
\[
            G_\infty(s)=(2\pi)^{-2s}
                         \Gamma(s-1/3)\Gamma(s-2/3).
\]
The local denominator $1-3^{3s-4}$ stays away from zero there.
By \cite[(6.11)--(6.13)]{DFDS}, the local combination has bounded
coefficients for bounded $v_\la(x)$ and involves only $x$ and
$\nu\lambda^j x$ with $\nu^6=1$, $2\le j\le v_\la(x)+5$.
Thus no prime away from $3$ changes.

By \eqref{supplement} every primary class character modulo $9$
is $\bar\chi_u(\xi)$ for a unit times a bounded power of $\lambda$.
Write
\[
 d=c v^2 t^3,\qquad cv\ {\rm squarefree},\qquad
 |c|_K\asymp C,\quad |v|_K\asymp V,\quad |t|_K\asymp T.
\]
We allow $(t,cv)\ne1$. For $(u,cvt)=1$ we have
$\chi_u(d)=\bar\chi_u(c^2v)$, so Mellin inversion expresses
$P_1(d,1;A,b)$ as the integral of $\psi_{bcvt}(\xi c^2v,s)$
against $A^{s-1}\wh W(s-1/2)$. We shift to $s=1+\eta+i\tau$
with $0<\eta<1/12$ sufficiently small in terms of $\eps$.

The subscript on $\psi$ may always be replaced by its radical.
To track the dependence on $b$, apply \cite[Corollary~6.2]{DFDS} to express $\psi_{bcvt}$ through unrestricted
series with argument $x=\xi c^2(v/w)y$, where $w\mid v$ and
$y\mid bt$ is squarefree and prime to $cv$. On $\Rea s\ge1+\eta$
the multiplier is $\ll_* |wy|_K^{-1/2}$. Indeed the choices at
primes of $v$ cost at most $|w|_K^{3/2-2\Rea s}$ and those at the
other omitted primes at most $|y|_K^{1/2-\Rea s}$. The inverse
factors cost at most $\prod_{\pp\mid bcvt}(1-(\Nm\pp)^{-1})^{-1}$.
At $\Rea s=4/3$ the respective exponents are $-7/6$ and $-5/6$.
Hence the residue is $\ll_*\ind_{c=1} A^{1/3} V^{-1/6}$, with
total squared contribution
\[
 \ll_* A^{2/3}\sum_{V^2T^3\ll D}^{\rm dyadic} T V^{2/3}
                    \ll_* A^{2/3}D^{1/3}.
\]

Put $W_0=|w|_K$, $Y_0=|y|_K$ and
$Z_0=C\sqrt{VY_0/W_0}\asymp\sqrt{\Nm x}$. To shorten $Z(x,s)$
on the new line, shift the contour in
\[
  \frac{1}{2\pi i}\int_{\Rea z=7/4}
     \frac{p(z)Z(x,z)}{p(s)}
     \frac{Z_0^{z-s}e^{(z-s)^2}}{z-s}\dd z
\]
to $\Rea z=1/4$, picking up only $Z(x,s)$ at $z=s$. Apply the
functional equation on the new line and expand both integrals
absolutely. On each dyadic block of moduli shift to
$\Rea z=1+2\eta$ in the first integral and $\Rea(2-z)=1+2\eta$
in the second. Here we partition only the Gauss sum modulus, leaving the
zeta factor intact. Neither shift crosses $z=s$, and the finite
sums introduce no poles. The zeta factors
and $1/\zS(3s-2)$ are bounded absolutely, and the Gaussian
absorbs the vertical growth in \cite[(6.11)--(6.13)]{DFDS}.
The loss $Z_0^\eta$ is absorbed by choosing $\eta$ sufficiently
small in terms of $\eps$. Apart from a polynomial in $1+|\tau|$, the factors outside the
sums are $O_*(1)$ uniformly in the norm and class of $x$.

Put $v'=(v/w)y$. By \cite[Lemmas 3.1--3.2]{DFDS}, in both series
the moduli away from $3$ with nonzero Gauss sum have the form
\[
     h^3 j^2 n,\qquad h\mid c,\quad j\mid v',\quad
               (n,cv')=1,\quad n\ {\rm squarefree}.
\]
With $H_0=|h|_K$, $J_0=|j|_K$, the unnormalized local size is
$H_0^2 J_0^{3/2}$. Up to class factors at $3$, the argument coupled
to $n$ is $c^2v'h^3j^2$, giving the factor
$\sqrt{|n|_K}\GG(n)\chi_n(c)\bar\chi_n(v'/j)$.
The weight on $n$ is a fixed dyadic cutoff times
$(|n|_K/N)^{1/2-z}$ or $(|n|_K/N)^{1/2-(2-z)}$, independent
of $c,v$ apart from finitely many class characters.
Removing $j$ leaves the condition $(n,j)=1$. Thus $n\sim N$
gives $P_1(c,v'/j;N,j)$ in \eqref{polynomial} with multiplier
$\ll_* H_0^{-1}J_0^{-1/2}$ and weight seminorms polynomial in the
height. We may restrict to
\begin{equation}\label{Nineq}
        N\ll Z_0/(H_0^3 J_0^2)
\end{equation}
with rapid decay beyond this range. In the reflected integral we have
$(\Nm x)^{1-z}Z_0^{z-s}\ll Z_0^{\Rea(2-z)-\Rea s}$.
In the direct integral replace $2-z$ by $z$. Shifting each finite sum
farther right in the respective variable gives the decay.

For each $d$, Cauchy--Schwarz over divisors costs a divisor bound.
For fixed $t,y,w,h,j$ the map $v\mapsto v'/j$ is injective with
$|v'/j|_K\ll VY_0/(W_0J_0)$. Enlarging the ranges of $c,v'/j$
and applying $\mathcal P_1(\alpha)$ gives
\begin{equation}\label{localsaving}
 \ll_*
 \frac{1}{W_0Y_0 H_0^2 J_0}
 \cdot J_0\frac{VY_0}{W_0 J_0}(C+N)N^\alpha .
\end{equation}
The numerator $J_0$ comes from $(n,j)=1$ in \eqref{pairprop}.
Minkowski's inequality and the decay of $\wh W$ justify the
integrations over the heights.

Since $VY_0/W_0\gg1$, \eqref{Nineq} bounds \eqref{localsaving}
by
\[
 \ll_* \frac{C^{1+\alpha}
             V^{1+(1+\alpha)/2}Y_0^{(1+\alpha)/2}}
      {W_0^{2+(1+\alpha)/2}H_0^2 J_0}.
\]
The sums over $h,w$ converge absolutely, and the sum of
$|j|_K^{-1}$ contributes at most a logarithm. Since $y\mid bt$,
the sum of $Y_0^{(1+\alpha)/2}$ is
$O_*((|b|_K T)^{(1+\alpha)/2})$. Summing over $t$, we obtain
\[
 \ll_* |b|_K^{(1+\alpha)/2} C^{1+\alpha}
                    (V T)^{1+(1+\alpha)/2}
       \ll_* |b|_K D^{1+\alpha}
\]
since $CV^2 T^3\ll D$ and $0\le\alpha\le1$.
Summing the dyadic ranges proves \eqref{onedshort}.
\end{proof}

\Needspace{8\baselineskip}
\subsection{Proof of the mean square estimate}

\begin{proof}[Proof of Theorem~\ref{mean-square}]
We have $\mathcal P_2(1)$ trivially. Given $\mathcal P_2(\alpha)$
at $E=1$, Lemma~\ref{pairtrans} gives $\mathcal P_1(\alpha)$ for
all $E$. Apply the lemma to $J_2$ at $E=1$ and use
Lemma~\ref{pairshort} for $J_1$ in \eqref{pairrec}. This gives
\begin{align*}
 &\frac P A\left[
 |b|_K FL\left(\frac{A^2}{PFL}\right)^{1+\alpha}
   +\left(\frac A{FL}\right)^{2/3}
              \left(\frac{A^2}{PFL}\right)^{1/3}
 \right]\\
 &\hspace{18mm}\ll |b|_K A(A^2/P)^\alpha
                          + A^{1/3}P^{2/3},
\end{align*}
up to the factors in $\ll_*$. Balancing the first term against
the diagonal, we take $P=\max(D,A^{1+\beta})$ with
$\beta=\alpha/(1+\alpha)$. Including the diagonal gives
\[
          J_2(A,D,1;b)\ll_* |b|_K(D+A^{1+\beta}).
\]
Thus $\mathcal P_2(\beta)$ holds at $E=1$. Starting at $\alpha=1$
gives the exponents $1/2,1/3,\ldots$, so finitely many steps suffice
for each $\eps$. Apart from rapidly decreasing dyadic tails, the
parameters at each step are bounded by fixed powers of the preceding
ones. We can therefore choose the intermediate losses and seminorm
orders backwards. One more application of Lemma~\ref{pairtrans}
in each direction gives \eqref{initial-bound} for all $E$.
\end{proof}

\subsection{Averaging over prime cubes}

\begin{cor}\label{boosted}
In the notation of Theorem~\ref{mean-square},
\begin{equation}\label{boosted-bound}
       J_i(A,D,E;b)\ll_* |b|_K E\big(D+A^{2/3}D^{1/3}\big),
                       \qquad i=1,2.
\end{equation}
\end{cor}
\begin{proof}
By Theorem~\ref{mean-square} we may assume $L=(A/D)^{1/3}$ is large.
The prime ideal theorem gives $\gg L/\log(2L)$ primary primes
with $L\le|p|_K\le2L$. Replacing $d$ by $dp^3$ changes only
terms with $p\mid u$, which disappear. They are absent if $p\mid b$.
Otherwise writing $u=pv$ and using \eqref{twistmult} gives
$|p|_K^{-1/2} P_i(d,ep;A/|p|_K,b)$ up to a factor of absolute
value at most one. The weight on $v$ is $\theta(pv)$ and $ep$
enforces $(v,p)=1$. To use the common length $A/L$, apply Fourier
inversion in $\log(|p|_K/L)$ to the dilated weight on a slightly
larger interval. The $p$-factors have modulus one, the resulting
weight seminorms are integrable in the Fourier variable, and the
class weight takes only finitely many forms.

Both $(d,p)\mapsto dp^3$ and $(e,p)\mapsto ep$ have multiplicities
bounded by divisor functions. Squaring, summing over $d,e$ and
averaging over $p$ gives
\[
 J_i(A,D,E;b)
 \ll_* L^{-1}J_i(A,8DL^3,E;b)
              +L^{-2}J_i(A/L,D,2EL;b)
\]
with the corresponding uniform bounds on the right. By
\eqref{initial-bound} this is
\[
 \ll_* |b|_K E\{DL^2+A/L+D/L+A/L^2\}.
\]
Our choice of $L$ proves \eqref{boosted-bound}.
\end{proof}

\section{The noncube terms}\label{sec:noncube}

Let $\Phi,W$ be smooth. For $s_j=\half+\nu_j$ write
\[
 \tau_{\nn}(r)=\sum_{mn=r}(\Nm m)^{-\nu_1}(\Nm n)^{-\nu_2},\qquad
 T=2+|\Ima\nu_1|+|\Ima\nu_2|.
\]
For $P\ge1$ and $X\ge2$ put
\begin{equation}\label{block}
 \Bsum(P,X)=
 \sfS_a\Phi(\Nm a/X)
 \sum_{\substack{r\in\IZ\\Hr\notin\cube}}
 \frac{\tau_{\nn}(r)\xi_a(Hr)}{\sqrt{\Nm r}}W(\Nm r/P).
\end{equation}

\begin{prop}\label{annular}
There exist $\eta,\delta>0$ and $k,C$ such that for
$|\Rea\nu_j|\le\eta$ we have
\begin{equation}\label{dyadic}
 |\Bsum(P,X)|\ll \|\Phi\|_k\|W\|_k T^C
                  X^{1-\delta}\min(P/X,X/P)^\delta .
\end{equation}
\end{prop}

Throughout the proof we suppress a fixed power of $T$ and a fixed
seminorm of each weight. Initially take $\eta$ sufficiently small.
For $1\le P\le X^3$ any fixed power saving over $X$ suffices after
decreasing $\delta$. We first give two auxiliary estimates.

\subsection{A bilinear Gauss sum}
For $U,V\ge1$, $Z=UV$, $k_0,b$ primary and $\theta$ a bounded function
of the primary class modulo $9$, put
\[
 \mathcal G=\sum_{(uv,b)=1}\theta(uv)\GG(uv)
      \bar\chi_{uv}(k_0)\mathcal W(\Nm u/U,\Nm v/V).
\]
Here $\mathcal W$ is smooth and $\|\theta\|_\infty\le1$.
There is an absolute $\gamma>0$ such that
\begin{equation}\label{bilinear}
 |\mathcal G|\ll (|bk_0|_K)^C\|\mathcal W\|_k Z^{1-\gamma}.
\end{equation}
Indeed, assume $U\ge V$. By \eqref{twistmult} only squarefree
$u,v$ occur and the cross factor is $\bar\chi_u(v)$. Separate the
weight and expand $\theta$ in characters. Cauchy--Schwarz and
Heath-Brown's cubic large sieve \cite[Theorem~2]{HB} give
\[
 |\mathcal G|\ll_\eps \|\mathcal W\|_k Z^{1/2+\eps}
                          (U+V+Z^{2/3})^{1/2}.
\]
This suffices when $V\ge Z^\beta$ for any fixed small $\beta>0$.
Otherwise fix $v$ and apply \eqref{boosted-bound} for $i=1$, $d=1$ and
$e=k_0v$. The cross factor enforces $(u,v)=1$ and $\theta(uv)$
is a class weight in $u$. Bounding the single term in
$J_1(U,1,2|k_0|_K V;b)$ by the whole mean square and summing
over $v$ gives
\[
 |\mathcal G|\ll_\eps
 \|\mathcal W\|_k (Z|bk_0|_K)^\eps |bk_0|_K^{1/2}
                         U^{5/6}V^{3/2}.
\]
As $U^{5/6}V^{3/2}=Z^{5/6}V^{2/3}$, choosing $\beta$ and then
$\eps$ small proves \eqref{bilinear}.

\subsection{The squarefree sieve}
When we remove squarefreeness, we extend the symbol by
$\xi_a^0(r)=(r/a)_3$ on primary $r$, keeping all zeros at
primes of $a$. On squarefree $a$ this agrees with $\xi_a(r)$.
We shall use the bound
\begin{equation}\label{tail}
 \sum_{a\asymp X}\ \sum_{\substack{d^2\mid a\\\Nm d>D}}
 \left|\sum_{\substack{r\in\IZ\\Hr\notin\cube}}
       \frac{\tau_{\nn}(r)\xi_a^0(Hr)}{\sqrt{\Nm r}} W(\Nm r/P)\right|
 \ll_\eps (XP)^\eps P^\eta
       \big(XD^{-1/2}+X^{1/3}P^{1/2}\big).
\end{equation}
Here $1\le D\le\sqrt X$ and the outer sum is over primary $a$.
The cubes restored to the inner sum cost
$O_\eps(X^{1+\eps}/D)$ by \eqref{sumcub} and the count of multiples
of $d^2$. If $a$ is a cube, the trivial estimate for the full sum
gives the second term of \eqref{tail}, including divisor multiplicities.

Write $a=l v^2 t^3$ with $lv$ squarefree, and fix dyadic lengths
$L,V,J$ for $l,v,t$, so $LV^2J^3\asymp X$. The condition
$d^2\mid a$ implies $d\mid vt^2$, hence $VJ^2\gg D$.
For $lv\ne1$ the primitive character $\xi_{lv^2}$ has conductor
norm $\asymp LV$. For fixed $v$ and $u\in\R$ we claim that
\begin{equation}\label{tailms}
 \sum_{\substack{l\sim L\\lv\ {\rm squarefree}\\lv\ne1}}
 |L(\half+iu,\xi_{lv^2})|^2
 \ll_\eps (LV)^\eps(1+|u|)^C
                   \big(L+\sqrt{LV}+LV^{1/3}\big).
\end{equation}
Use the approximate functional equation with both lengths of order
$\sqrt{LV}(1+|u|)$. For clarity, integrate the completed function
at $\half+iu+z$ against $e^{z^2}\dd z/z$, dividing by its completion
factor at $\half+iu$. Shift from $\Rea z=2$ to $-2$ and apply the
functional equation. On each dyadic block the factors depending on
the conductor separate as imaginary powers times real powers of
$F/(LV)\asymp1$. Taking $\Rea z=\eps$ on the two positive lines
and moving farther right for the tails gives rapid decay beyond
the stated length, by Stirling's formula. Root numbers have modulus one.

Separate powers of $\la$ with the summable coefficients $3^{-j/2}$.
For the other indices write $n=n_1 n_2^2 n_3^3$ with $n_1n_2$
squarefree. With $n_2,n_3$ fixed, reciprocity leaves a cubic large
sieve in $l,n_1$. Factors involving $v$ are absorbed in the coefficients,
and those involving $l,n_2,n_3$ outside the $n_1$-sum have modulus
at most one. On $n_1\sim N$ the squared coefficient norm after
removing the factors $(\Nm n_2)^{-1}(\Nm n_3)^{-3/2}$ is $O(1)$
up to small powers. The large sieve gives
$O_\eps((LN)^\eps(L+N+(LN)^{2/3}))$. Minkowski's inequality sums
the two removed factors with at most logarithmic loss on the
effective range. Using $N\ll\sqrt{LV}(1+|u|)$ with rapid decay
beyond it proves \eqref{tailms} for both sums.

For the full $r$-sum in \eqref{tail} use Mellin inversion and move
to $\Rea z=\eta$, where $\Rea(s_i+z)\ge1/2$. The imprimitive
Euler factors at $3t$ cost $O_\eps(X^\eps)$. The bound
\eqref{tailms} holds throughout $1/2\le\Rea s\le1/2+2\eta$
by the three-lines theorem applied to the vector of $L$-values
and the trivial bound at $\Rea s=2$ (divide by a fixed power of
$2+s$ first). Cauchy--Schwarz in $l$ and rapid decay of $\wh W$
now give, up to small powers and $P^\eta$,
\[
 VJ\big(L+\sqrt{LV}+LV^{1/3}\big)
             \ll X(VJ^2)^{-1/2}\ll XD^{-1/2}.
\]
Here the multiplicity in $d$ costs at most $\tau(a)$.
This proves \eqref{tail}.

\subsection{Reflection in the squarefree parameter}
Fix a small $\alpha>0$, to be chosen below, and suppose
$P\le X^{1+\alpha}$. Insert $\mu^2(a)=\sum_{d^2\mid a}\mu(d)$
in \eqref{block}, using $\xi_a^0$. We can assume $X$ large enough
to exclude $a=1$ from the support. Put $D=X^\sigma$ with
$0<\sigma<\alpha$. The terms $\Nm d>D$ save a power by
\eqref{tail}, provided $\eta,\eps$ are small enough in terms
of $\sigma$ and $\alpha$.

For $\Nm d\le D$ write $a=d^2 b$ and fix $r$ with $I=Hr\notin\cube$.
The sum in $b$ is twisted by the nonprincipal character $\xi_I$.
Indeed $\xi_a^0(I)=\chi_I(d^2)\chi_I(b)$ by reciprocity.
For primary $b$ we have
$\chi_I(b)=\xi_I(b)\ind_{(b,3I)=1}$. Extend the sum in $b$ to
all integral ideals and impose this condition by inclusion-exclusion.
By \eqref{rawFE}, the sum at fixed $d$, before multiplication by
$\mu(d)$, becomes
\begin{equation}\label{reflected}
 \chi_I(d^2)\epsilon_{\xi_I}
 \sum_{\substack{f\mid\rad(3I)\\(f,\ff_{\xi_I})=1}}
 \mu(f)\xi_I(f)\frac{L_f}{\sqrt{c_KF}}
 \sum_g\bar\xi_I(g)\widetilde\Phi\!\left(\frac{L_f\Nm g}{c_KF}\right),
 \qquad L_f=\frac{X}{\Nm(d^2 f)} ,
\end{equation}
where $F=\Nm\ff_{\xi_I}$. The sum over $g$
is $O(F/L_f)$ in absolute values even when $F<L_f$, by rapid decay.
Thus the bound at fixed $d,r$ is $O_\eps(P^\eps\sqrt F)$.

Write $r=wz$, putting into $w$ every prime power of $r$ whose
prime divides $H$ or whose exponent is at least two. Then $z$ is
squarefree, $(z,Hw)=1$ and
\begin{equation}\label{sizes}
 \#\{w\asymp W_0\}\ll_{H,\eps}W_0^{1/2+\eps},\qquad
 F\ll_H P/\sqrt{W_0},\qquad \Nm f\ll_H\sqrt{W_0}.
\end{equation}
For the first estimate, outside $H$ every such $w$ is a square
times a cube. For the other two, write $Hw=c_1c_2^2c_3^3$ with
$c_1c_2$ squarefree. Then $\ff_{\xi_I}=\la^e(c_1c_2 z)$ and
$f\mid\rad(3Hw)$, with $\Nm\rad(Hw)\ll_H\sqrt{W_0}$.
There are $O(P/W_0)$ choices of $z$ at fixed $w$. The contribution
of this range to \eqref{block} is consequently
\begin{equation}\label{crude}
       \ll_\eps D P^{1+\eta+\eps} W_0^{-3/4}.
\end{equation}
This suffices for $P\le X^{1-\alpha}$. For the remaining $P$ it
also suffices when $W_0>X^\beta$, with $\beta>0$ small and
$\alpha,\sigma,\eta,\eps$ sufficiently small in terms of $\beta$.

It remains to treat $X^{1-\alpha}<P\le X^{1+\alpha}$ and
$W_0\le X^\beta$. Since $F/L_f\ll_H D^2P/X$, we may restrict
$\Nm g\le X^{2\sigma+2\alpha}$ at negligible cost by rapid decay.
Write $r=mn$ and separate the prime powers of $w$ as $w=w_1w_2$,
$m=w_1u$, $n=w_2v$. Then $uv=z$ is squarefree of norm
$\asymp P/W_0$ and prime to $Hw$. For large $X$ this ensures $z\ne1$,
hence $Hmn\notin\cube$ automatically.

Fix the primary class of $z$ modulo $9$, so $e$ and the local
factors at $\la$ are fixed. Since $f\mid\rad(3Hw)$ and
$(z,Hw)=1$, the admissible $f$ are now independent of $z$.
Let $f',g'$ be the primary parts of
$f,g$ away from $3$. By \eqref{rootfac} and \eqref{twistmult},
the part of $\chi_I(d^2)\xi_I(f)\epsilon_{\xi_I}\bar\xi_I(g)$
depending on $z$ is, up to the fixed class factor,
\begin{equation}\label{phaser}
       \GG(z)\bar\chi_z(k_0),\qquad
       k_0=c_1(d^2 f')^2g'.
\end{equation}
Indeed $\GG(c_1z)=\GG(c_1)\GG(z)\bar\chi_z(c_1)$, and
$\chi_z(d^2f')=\bar\chi_z((d^2f')^2)$, with the zeros retained.
The condition $(z,Hw)=1$ is imposed separately. The factor
$\GG(uv)$ vanishes unless $uv$ is squarefree.

Split $u,v$ at dyadic lengths $U,V$, so $UV\asymp P/W_0$.
The normalized weight has bounded seminorms up to powers of $T$
after removing $P^\eta$ for the shifts and the factor
\[
        \frac{L_f}{\sqrt{FP}}\ll \frac{X\sqrt{W_0}}{P}.
\]
In fact $F$ is a fixed multiple of $\Nm(uv)$ on this class and
the logarithmic derivatives of $\widetilde\Phi$ are bounded
uniformly. We can now apply \eqref{bilinear} with $b=\rad(Hw)$.
All the auxiliary norms $\Nm b,\Nm k_0$ and the number of choices
of $d,w,w_1,f,g$ are bounded by $O_H(X^{C(\alpha+\beta+\sigma)})$,
with an absolute $C$. After dyadic summation the bound is
\[
   \ll_\eps X^{1+C'(\alpha+\beta+\sigma+\eta)+\eps}P^{-\gamma}.
\]
Choose $\beta$ sufficiently small in terms of $\gamma,C'$, then
$\alpha$ sufficiently small in terms of $\beta$, and then
$0<\sigma<\alpha/2$. Finally choose $\eta,\eps$ sufficiently small.
This bound, \eqref{crude} and \eqref{tail} all save a fixed power of $X$.

\subsection{Reflection in the two \texorpdfstring{$L$}{L}-functions}
Suppose $P>X^{1+\alpha}$. Restoring $Hr\in\cube$ in \eqref{block}
costs $O(XP^{-1/8+\eta})$ by \eqref{sumcub}.
For the full sum over $r$ at fixed $a$ apply Mellin inversion to
$W$ and write
\[
 L^S(s_j+z,\xi_a)=(1-\xi_a(\la)3^{-s_j-z})L(s_j+z,\xi_a).
\]
Split $a$ into primary classes modulo $9$. On each class
$\xi_a(\la)$ is fixed by \eqref{supplement}, being $\chi_a(\lambda)$
for $e=0$ and zero for $e=2$. The conductor norm is $F_a=3^e\Nm a$.
Expanding the local factors gives a bounded linear combination
with $P_0=P/3^i$, $0\le i\le2$, in place of $P$. Move the Mellin
line from $1$ to $-1$ and apply both functional equations. There
are no residues since $a\ne1$. With $h=(\nu_1+\nu_2)/2$, each term is
\begin{equation}\label{dual}
 \begin{gathered}
 \epsilon_a^2(c_K F_a)^{-2h}
 \sum_r\frac{\tau_{-\nn}(r)\bar\xi_a(r)}{\sqrt{\Nm r}}
 W^\vee_{\nn}\!\left(\frac{P_0\Nm r}{(c_K F_a)^2}\right),
 \\
 W^\vee_{\nn}(y)=\av1\wh W(-z)
 \prod_{j=1}^2\frac{\Gamma(1-s_j+z)}{\Gamma(s_j-z)}y^{-z}\dd z .
 \end{gathered}
\end{equation}
Here $r$ runs over all nonzero integral ideals. The gamma
arguments in each quotient have opposite imaginary parts, so
the exponential factors in Stirling's formula cancel. Moving
the line to $-1/4$ or to the right shows that the transformed weight
and any fixed number of its logarithmic derivatives are
$O_B(y^{1/4}(1+y)^{-B})$ with the suppressed polynomial dependence
on the heights and seminorms.

For $P\le X^3$ consider a dyadic interval $\Nm r\asymp D'$.
The ranges $D'>X^{1-\alpha/2}$ contribute negligibly by the decay
just proved. Write $r=\la^j d$ with $d$ primary, so
$\Nm d\asymp D'/3^j=D_0$. We need only nonempty ranges,
so $D_0\gg1$. The factor $\bar\xi_a(\la^j)$ is fixed on each
class and bounded uniformly in $j$. Separate the functions of $\Nm a/X$
and $\Nm d/D_0$ by Fourier inversion. By \eqref{rootfac} the
$a$-sum, apart from bounded class factors and $O(X^{2\eta})$,
has the form $\sqrt X P_2(d,H;X,1)$ of \eqref{polynomial}, since
\[
 \xi_a(H)\bar\xi_a(d)=\chi_a(H)\overline{\chi_a(d)} .
\]
The squarefree condition is automatic from $\GG(a)^2$.
By Cauchy--Schwarz in $d$ and \eqref{boosted-bound} with $E=\Nm H$,
the contribution for this $j$ is
\begin{align*}
 &\ll_\eps X^{1/2+2\eta+\eps}(D')^{\eta+\eps}
       \sqrt{\frac{D_0}{D'}}\,
       (D_0+X^{2/3}D_0^{1/3})^{1/2}\\
 &\ll_\eps 3^{-j/2}X^{1+3\eta+2\eps}(D'/X)^{1/6}.
\end{align*}
Since $D'/X\le X^{-\alpha/2}$ we save a power after summing,
on decreasing $\eta,\eps$ once more. Finally, for $P>X^3$ the
bound $W^\vee_{\nn}(y)\ll y^{-2}$ gives
$O(X^{1+2\eta}(X^2/P)^2)$ by absolute convergence. Together with
the restored cubes this proves \eqref{dyadic} for some $\delta>0$,
completing the proof of Proposition~\ref{annular}.

\section{Continuation and the sharp cutoff}\label{sec:completion}

\subsection{Proof of Theorem~\ref{tube}}
Take $\Omega$ smooth on $[0,\infty)$, equal to one on $[0,1]$
and zero on $[2,\infty)$. Then $\psi(y)=\Omega(y)-\Omega(2y)$
is supported on $[1/2,2]$ and
$\sum_{j\ge0}\psi(y/2^j)=1$ for $y\ge1$. For each squarefree
$a\ne1$ we have
\begin{equation}\label{expandP}
 L^S(s_1,\xi_a)L^S(s_2,\xi_a)=
 \sum_{j\ge0}\sum_{r\in\IZ}
 \frac{\tau_{\nn}(r)\xi_a(r)}{\sqrt{\Nm r}}\,\psi(\Nm r/2^j).
\end{equation}
Indeed the identity holds first for $\Rea s_i>1$. The $j$th block
is the Mellin integral of
$\wh\psi(z)2^{jz}L^S(s_1+z,\xi_a)L^S(s_2+z,\xi_a)$.
Both $L$-functions are entire, so moving the line arbitrarily
far to the left gives normal convergence on compact sets for
this fixed $a$.

Restrict first to $|\Rea s_i-1/2|<\eta$ with $\eta<1/6$.
For $\Rea w>2$ we may sum \eqref{expandP} over $a$ in dyadic
blocks. Within each such block the sum in $a$ is finite. The
terms with $Hr\in\cube$ give the cube part of \eqref{open} by
absolute convergence. The others give
\begin{equation}\label{localser}
  \sum_{i,j\ge0}2^{-iw}\Bsum(2^j,2^i),
  \qquad \Phi(y)=\psi(y)y^{-w},\quad W(y)=\psi(y).
\end{equation}
The block $i=0$ is empty. Proposition~\ref{annular} gives
normal convergence of \eqref{localser} for $\Rea w>1-\delta$,
with polynomial growth on compact subsets of the real base.
In fact the sum of $2^{-\delta|i-j|}$ over $j$ is bounded uniformly
in $i$, and $\|\Phi\|_k$ grows at most polynomially in $|\Ima w|$.

Write $\sigma_i=\Rea s_i$, $\sigma=\min_i\sigma_i$, $u=\Rea w$,
and decrease $\delta$ so that $\delta<1/2$. We have proved that
$\ZZ-\ResH(\ts)/(w-1)$ is holomorphic on the union of the tubes
with bases
\[
 \begin{array}{ll}
 B_0:\ \sigma>1/3, & u>2,\\
 B_1:\ \sigma>5/4, & u>1/2,\\
 B_2:\ |\sigma_i-1/2|<\eta\quad(i=1,2), & u>1-\delta .
 \end{array}
\]
For $B_0$ use convexity in \eqref{triple}, which gives
$L^S(s_i,\xi_a)\ll_\eps(\Nm a)^{\max(1-\sigma_i,0)/2+\eps}$
up to a polynomial in $|\Ima s_i|$. For $B_1$ use \eqref{ratio},
and for $B_2$ combine \eqref{cubeD} and \eqref{localser}.
The continuations agree on the overlaps with $B_0$.

By Bochner's tube theorem \cite{Boch} we may pass to the convex
hull of this connected base. It contains every point with
$\sigma>1/2-\eta$ and $u>1-\delta$. Indeed, at the same $u$
take a point of $B_2$ with both coordinates strictly below the
target coordinates. Extend the segment through the target until
it reaches $B_1$.

Polynomial growth persists on compact subsets of the new base.
To see this, take a bounded connected open subset of the original
base with closure inside it and with convex hull containing the
given compact set. Such a subset exists by compactness and
connectedness. Divide the function by
$((B+s_1)(B+s_2)(B+w))^N$ for sufficiently large $B,N$.
The resulting bounded function $f$ retains its bound on the
convex hull, by applying the tube theorem to $1/(f-c)$ for every
$c$ outside the closed disc of that bound and using uniqueness.

Mellin inversion for smooth $\Phi$ now gives \eqref{shifted}
on moving the $w$-line from $3$ to $1-\delta/2$. The error
depends on $\Phi$ through a fixed seminorm on each fixed support.
Since $\ResH(\half,\half)=C_H$, this also proves the smooth case
of Theorem~\ref{central}.

\subsection{Proof of Theorem~\ref{central} for the sharp cutoff}
To control the endpoints we use the absolute second moment
of the same family. By \cite[Theorem~1.2]{Hong}, absorbing the
secondary term into the error, there is a $\delta_0>0$ such that
\begin{equation}\label{absprior}
 M_W(Y):=\sfS_a |L^S(\half,\xi_a)|^2 W(\Nm a/Y)
  =Y\{A(W)\log Y+B(W)\}+O_W(Y^{1-\delta_0}).
\end{equation}
Omitting $a=1$ has no effect for large $Y$. Linearity extends
the result from nonnegative smooth weights to arbitrary smooth
weights by taking differences and using uniqueness of $A,B$.

We record the uniformity needed for shrinking intervals. On the
Fr\'echet space of smooth weights supported in a fixed compact
subinterval of $(0,\infty)$, $A$ is the pointwise limit of the
continuous linear functionals $M_W(Y)/(Y\log Y)$. It is continuous
by the uniform boundedness principle. The same argument applied
to $M_W(Y)/Y-A(W)\log Y$ gives continuity of $B$. A further
application to the error in \eqref{absprior} divided by
$Y^{1-\delta_0}$ gives the uniform bound
$O(Y^{1-\delta_0}\|W\|_k)$ for $Y\ge2$ and some $k$.

For $W_t(y)=W(ty)$, $t>0$, comparison at $Y$ and $Y/t$ gives
\[
 A(W_t)=t^{-1}A(W),\qquad
 B(W_t)=t^{-1}\{B(W)-A(W)\log t\}.
\]
In particular $A(W)=a_0\int W(y)\dd y$ for a constant $a_0$.
Indeed the distribution $\varphi\mapsto A(y^{-1}\varphi(\log y))$
is translation invariant and hence annihilates derivatives,
which are exactly the test functions of integral zero. Applying
the same argument to $B(W)-a_0\int W(y)\log y\dd y$ gives
\[
 B(W)=\int_0^\infty W(y)(b_0+a_0\log y)\dd y
\]
for some $b_0$.

Approximate $\ind_{(1/2,1]}$ by a smooth weight between zero
and one which agrees with it outside intervals of radius
$\Delta$ about the two endpoints, where $0<\Delta<1/8$.
Majorize each interval by a nonnegative smooth bump of bounded
height and width $O(\Delta)$. All three weights can be taken
with $k$th seminorm $O_k(\Delta^{-k})$. Since
$|\xi_a(H)L^S(\half,\xi_a)^2|\le |L^S(\half,\xi_a)|^2$,
applying \eqref{absprior} to the bumps and \eqref{shifted} to
the approximation yields, for some $\delta_1>0$ and $k$,
\[
 S_H(Y)-S_H(Y/2)=\tfrac12 C_HY+
 O_H\big(Y\Delta\log(2Y)+Y^{1-\delta_1}\Delta^{-k}\big).
\]
The change in the main term is $O_H(Y\Delta)$. Taking
$\Delta=Y^{-b}$ for sufficiently small fixed $b>0$ and large $Y$,
then summing over $Y=X/2^j$ down to a bounded range, proves the
assertion with a possibly smaller $\delta$.

\begingroup
\small
\Needspace{26\baselineskip}

\endgroup
\end{document}